\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xcolor,tikz}
\usepackage{xurl,placeins}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={Stability of the extra edge vertex in near-extremizing symmetric decagons},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\numberwithin{equation}{section}
\PaperTitle{Stability of the extra edge vertex in near-extremizing symmetric decagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{7 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(V\) be the vertex index, \(W\) its restriction to origin-centered
enclosing quadrilaterals, and \(\delta\) the untranslated linear
Banach--Mazur distance excess from the affine-regular hexagon. For
origin-symmetric decagons near the limiting centering-gap coefficient
\(1/4\), put \(D=\max\{0,1/4-(W-V)/\delta^2\}\). Conditional on the stated
hexagon results and local comparisons, we prove that in positively ordered anchored
coordinates the extra vertex \((x,y)\) beside the split corner satisfies
\[
 |-x-(2-\sqrt2)|+
 \left|\frac{y-x-1}{\delta}-(1+\sqrt2)\right|\le C(D+\delta).
\]
The linear order in \(D\) is sharp for tangential drift. The upper argument
also gives \(W-V\le\delta^2/4+C\delta^3\) for nearby origin-symmetric
polygons with at most ten vertices. The proof resets the radial sum of a
centered comparison and uses two support deficits to isolate the actual
extra vertex.
\end{abstract}
\PaperAssuranceStatus{The stability estimate and the gap upper bound
are provisional and conditional on earlier results identified in the paper.
Written arguments, AI component and manuscript reviews, and finite
checks support the conclusions. The finite checks cover selected algebra
and examples. Treating the results as established requires further
examination of the continuous arguments and their imported premises. No qualified
human mathematical examination or formal proof verification is documented.}
\section{The stability estimate}\label{sec:intro}

For a planar convex body \(K=-K\) with interior, let \(N_K\) be its gauge.
If a polygon \(P\) contains \(K\), put
\[
 c_K(P)=\sum_{p\in\operatorname{vert} P}N_K(p),\qquad
 V(K)=\inf_{P\supset K}c_K(P),\qquad
 W(K)=\inf_{\substack{P\supset K,\ P=-P\\
                     \#\operatorname{vert} P=4}}c_K(P).
\]
Vertices are actual extreme points. The index \(V\) was introduced by
Bezdek and Litvak~\cite{BL}. Put \(a_0=-e_1\), \(d_0=e_2\), \(c_0=(1,1)\), and
\(H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm c_0\}\), so
\(N_H(x,y)=\max\{|x|,|y|,|x-y|\}\). The untranslated linear distance excess is
\[
 \delta(K)=\inf\{h\ge0:\ H\subset AK\subset(1+h)H,\ A\in\mathrm{GL}_2(\mathbb R)\}.
\]
The quantities \(V,W,\delta\) are invariant under invertible linear maps.
Let \(\mathcal P_{10}\) be the class of such origin-symmetric polygons
with at most ten actual vertices. For \(K\in\mathcal P_{10}\) with
\(\delta=\delta(K)>0\), use
\[
 \begin{gathered}
 R=\frac{W(K)-V(K)}{\delta^2},\qquad D=(1/4-R)_+,\qquad
 \rho=\sqrt2,\quad T=1+\rho,\\
 B=T/2,\qquad \tau=\rho-1,\qquad s_0=2-\rho=\rho/T,\qquad
 \sigma_*=T+1/s_0=T/s_0 .
 \end{gathered}
\]

The limiting upper coefficient over \(\mathcal P_{10}\) is \(1/4\)
under the premises below~\cite[Propositions 6.2 and 7.7]{Decagon}.
The split-corner theorem~\cite[Theorem 1.1]{Split} describes the two
vertices approaching one corner of \(H\) along sequences with \(R\to1/4\).
The same sequences have an additional vertex approaching an adjoining
open edge. Here we bound its tangential position and normal lift in
terms of the shortfall \(D\) and the scale \(\delta\).
An upper bound on the lift requires tracking a support deficit at
the vertex itself, since a bound on its unscaled position would lose
a factor of \(\delta\).

Write \(z_0=(-s_0,1-s_0)\). Fix pairwise disjoint small neighborhoods
of \(a_0,d_0,c_0,z_0\) and their negatives. The \(z_0\) neighborhood meets
\(\partial H\) only on the open edge \(a_0d_0\), and the angular
sectors of different marked points are disjoint. For a positive control
bound \(C_{\rm ch}\), an \emph{admissible marked chart} of \(K\) consists
of a normalized body \(K^\sharp=L_h K\), where \(L_h\) is invertible,
and a map \(A_h\) satisfying
\[
 h=\delta,\qquad H\subset A_hK^\sharp\subset(1+h)H,\qquad
 \|A_h-I\|\le C_{\rm ch}h .
\]
In \(K^\sharp\), the two actual vertices \(a_0,w\) belong to the
neighborhood of \(a_0\), the exact actual vertex \(d_0\) and the unique
vertex near \(c_0\) fill their respective slots, and \(z=(x,y)\) is the
actual vertex near \(z_0\). Their negatives occupy the opposite
neighborhoods. The marking places neither an error bound on \(z\) nor
a cyclic order on the two vertices in the \(a_0\) neighborhood. The
near-identity condition is on \(A_h\) in these normalized coordinates.
Figure~\ref{fig:chart} shows the marked configuration.

\begin{theorem}\label{thm:stability}
Assume the hexagon premises \textup{(H1)--(H2)} and the specific
predecessor results identified in Section~\ref{sec:setup}.
There are common positive \(r_0,D_0,C\) such that for \(K\in\mathcal P_{10}\)
with \(0<\delta\le r_0\) and \(D\le D_0\), the body is a genuine decagon.
There is an admissible marked chart with \(C_{\rm ch}\le C\) in which
\(a_0,w,z,d_0\) are four consecutive actual vertices in one cyclic
direction, \(|w-a_0|\le C\delta\), and
\begin{equation}\label{eq:stability}
 |-x-s_0|+
 \left|\frac{y-x-1}{\delta}-T\right|\le C(D+\delta).
\end{equation}
The tangential dependence on \(D\) has sharp linear order. More precisely,
for every function \(r(\delta)\to0\), there is a sequence from the
published witness family with \(\delta,D\to0\) and \(r(\delta)=o(D)\),
along which \(|-x-s_0|\) has order \(D\) in every admissible marked
chart sequence with fixed control bound.
\end{theorem}

\begin{corollary}\label{cor:remainder}
Under the same premises, for every \(K\in\mathcal P_{10}\) with
\(0<\delta\) sufficiently small,
\[
 W(K)-V(K)\le \delta^2/4+C\delta^3
\]
with a common \(C\).
\end{corollary}

The comparison quadrilateral is within \(O(h^2)\) of \(W\). Resetting
its radial sum to \(T\) improves the leading cost quadratically, while
repairing its sides costs at most \(O(h)\) times the radial displacement.
This gives the \(O(h)\) radial rate needed to retain the finite errors
in the scalar gap bound. Near the maximum of that bound, the finite
inequalities force two small support deficits at a point of \(K^\sharp\).
In a convex representation of this point, the two deficits control
different vertices. The extra vertex must carry nearly all the weight.
Its own polar deficit is needed to recover the normalized lift in
\eqref{eq:stability}. The positive split direction then fixes the
order of the two vertices at \(a_0\). Section~\ref{sec:sharpness}
uses the published witnesses to test the tangential rate and exhibits
a reversed chart with a different limiting lift.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=2.05,font=\small]
\definecolor{edgeblue}{RGB}{28,83,119}
\draw[densely dashed,gray,thin]
 (-1,0)--(0,1)--(1,1)--(1,0)--(0,-1)--(-1,-1)--cycle;
\draw[edgeblue,line width=.85pt]
 (-1,0)--(-.94,.18)--(-.61,.51)--(0,1)--(.95,.89)--(1,0)
 --(.94,-.18)--(.61,-.51)--(0,-1)--(-.95,-.89)--cycle;
\foreach \x/\y in {-1/0,-.94/.18,-.61/.51,0/1,.95/.89,1/0,.94/-.18,.61/-.51,0/-1,-.95/-.89}
  \fill[edgeblue] (\x,\y) circle (.9pt);
\fill (0,0) circle (.7pt) node[below=1pt] {$0$};
\node[left] at (-1,0) {$a_0$};
\node[left=2pt] at (-.94,.18) {$w$};
\node[above left=1pt] at (-.61,.51) {$z$};
\node[above] at (0,1) {$d_0$};
\node[right,gray] at (1,1) {$H$};
\end{tikzpicture}
\caption{The marked vertices in the anchored chart. The dashed outline is
\(H\). The positions and displacements in the decagon are schematic.}
\label{fig:chart}
\end{figure}

\FloatBarrier
\section{Premises and local coordinates}\label{sec:setup}

We use the following two hexagon results in the form stated
in~\cite[\S2]{Decagon}.
\begin{description}
\item[\textup{(H1)}] \(V(H)=W(H)=3+2\rho\), and every genuine
pentagon containing \(H\) has cost at least \(6\)
\cite[Theorem 1.1 and \S5]{Hexagon}.
\item[\textup{(H2)}] Up to the finite hexagon symmetries and cyclic
relabeling, every minimizing quadrilateral containing \(H\) is
\[
 \left(\left(\frac{T}{T-1},\frac{S}{T-1}\right),(0,Q),
       \left(-\frac{T}{T-1},-\frac{Q}{T-1}\right),(0,-S)\right),
 \qquad Q,S\ge1,\quad Q+S=T,
\]
with the three orientations specified in~\cite[Lemma 3.1]{Equality}.
\end{description}
The corrected value in (H1) is proved in~\cite{Hexagon}, which addresses
the earlier affine-regular hexagon equality assertion in~\cite{BL}. The additional inputs are the local contact and loss
interface and the smaller-case bounds of~\cite[\S\S3--6]{Decagon},
the witness estimate in its \S7, and the exact anchor and positive
split direction in~\cite[Theorem 1.1 and \S3.2]{Split}. The local
interface in the decagon paper points to the specific proofs used
from~\cite[\S\S3--6]{Sharp}.

We prove the uniform statements along extracted sequences with
\(\delta>0\), \(\delta\to0\) and \(D\to0\), and then give the
failure-sequence argument in Section~\ref{sec:insertion}. The limiting
upper bound~\cite[Proposition 6.2]{Decagon}, together with
\(R\ge1/4-D\), gives \(R\to1/4\).
For each fixed body the infimum defining \(\delta\) is attained:
choose a minimizing sequence of sandwich maps. The inner and outer
Euclidean ball bounds of \(K\) and \(H\) bound the maps and their
inverses. A convergent subsequence gives an invertible limit and
preserves both containments. Start the source normalization with
\(h=\delta\). A fixed hexagon symmetry and a linear change of the
body coordinates act on the sandwich map by composition and preserve
the same \(h\).

Use the anchored chart of~\cite[Lemma 3.1]{Decagon}. In the proof
below, \(K\) denotes \(K^\sharp\) when discussing points and gauge
values in this chart. Its sandwich map has the form
\[
 A_h=I+hX_h,\quad
 X_h=\begin{pmatrix}\alpha&\beta\\\gamma&\omega\end{pmatrix},
 \qquad D_X=\alpha-\gamma,\qquad J=\omega-\beta,
\]
with \(X_h\) bounded. In particular \(K\) is within \(O(h)\) of \(H\)
in Hausdorff distance. The actual unrestricted minimum is a genuine
quadrilateral. Write \(Q,S\ge1\) for the gauges of its two radial
vertices, \(Z=Q+S\), \(b=Z/2\), \(M=\max(Q,S)\), and \(t_h=M/Z\).
The corresponding boundary points of \(K\), after reversing the
appropriate sign, have weighted average
\(\bar v=(1-ha_1,1-ha_2)\in K\), where the coefficients are bounded.
Write \(u=a_2-a_1\). The source reflection and relabeling allow \(u\ge0\).
The initial bound is \(Z-T=O(\sqrt h)\).

Set \(\bar n=(-1,1)\) and \(q_c=-b\bar v\). The centered comparison
\(P_c\) is the genuine full-body enclosure with representatives
\(q_c\) and \(p_c=(q_c,a_0)\cap(-q_c,d_0)\), where \((v,w)\) denotes
the full line through \(v,w\). Independently, by
\cite[Lemma 3.1(1)]{Decagon}, \(a_0,d_0\in K\). These two points
may lie in faces at this stage. The source also gives a polar form
\[
 n=\bar n+h(E,-F)\in K^\circ,\qquad E,F\ge0,\qquad \sigma=E-F,\qquad
 n\cdot p_c=N_K(p_c)
\]
with bounded coefficients. The exact loss identity from
\cite[Lemma 3.1(4)]{Decagon} has nonnegative subtracted losses, so
\begin{equation}\label{eq:local-loss}
 W-V\le c_K(P_c)-V
 \le h^2\,\frac{(Q-S)^2Zu[\sigma(Z-1)-Zu]}{2(Z-1)^3}+O(h^3).
\end{equation}
It also gives \(0\le c_K(P_c)-W\le Ch^2\) and
\(N_K(\bar v)=1-O(h^2)\). The finite metric rows and actual near-contact
point of \cite[Lemma 3.1(5)]{Decagon} are
\begin{align}
 D_X&\ge -1/(M-1)-O(h),\label{eq:short-row}\\
 t_h(\sigma+D_X+F)+(1-t_h)(J+F)&\le 1+O(h),\label{eq:outer-row}\\
 J+F&\ge -O(h),\label{eq:inner-row}\\
 k\in K,\quad k&=(-t_h,1-t_h)+O(h),\qquad
      0\le1-n\cdot k=O(h^2).\label{eq:contact-point}
\end{align}
The source for the actual side and the last residual is the
\emph{proof} of~\cite[Lemma 6.1]{Sharp}.

After fixing vertex labels and passing to a subsequence, the
limiting hull is \(H\). The two smaller-case bounds in
\cite[Lemmas 4.1--4.2]{Decagon} are \(1/(16\rho)\) when the
\(a_0\) limit is unique and \(1/(4\rho)\) in the case with no
open-edge limit on \(a_0d_0\). Both are below \(1/4\). The
remaining possibilities consume all five opposite pairs: two
near \(a_0\), one each near \(d_0,c_0\), and one near the open
edge \(a_0d_0\), together with their negatives. Each such
limit counts an actual vertex, even when its distance from the
limiting point is larger than \(h\). The split theorem identifies
the exact \(a_0\) vertex and the \(O(h)\) displacement of the other
split vertex. We will identify the exact \(d_0\) vertex and order
the four marked vertices in Section~\ref{sec:insertion}.

\section{The centered radial reset}\label{sec:reset}

We first improve the inherited bound \(Z-T=O(\sqrt h)\). We move
the radial vertex of the feasible centered comparison from
\(q_0=q_c=-b\bar v\) to \(q_1=-B\bar v\), keeping the two anchor
lines. The new lines need not contain the body. The repair below
costs \(O(h|Z-T|)\), so the quadratic gain at the limiting radial
minimum can control the full radial drift. We use the full-body
repair mechanism of \cite[proof of Lemma~5.1]{Decagon} for this
change of radial sum.

For \(q\) near \((-B,-B)\), let \(p(q)\) be the intersection of
the lines through \(q,a_0\) and through \(-q,d_0\). It solves
\[
 \begin{pmatrix}
 q_y&-q_x-1\\
 -q_y-1&q_x
 \end{pmatrix}p(q)=\binom{-q_y}{q_x}.
\]
The determinant is \(-q_x-q_y-1\), which tends to
\(2B-1=\rho>0\). Thus \(p(q)\) is smooth with bounded derivatives
on a fixed neighborhood of \((-B,-B)\). Write \(p_i=p(q_i)\),
so \(p_0=p_c\), and set \(\varepsilon_q=|q_1-q_0|\). Then
\[
 \varepsilon_q=O(|Z-T|)=o(1),\qquad |p_1-p_0|=O(\varepsilon_q).
\]

\paragraph{Repairing containment.}
For \(v\in K\) the two signed side residuals are
\[
 f_1(q,p;v)=\det(q-p,v-p),\qquad
 f_2(q,p;v)=\det(p+q,v+q).
\]
The limiting pair of generators is
\((-B/\rho,B/\rho),(-B,-B)\), with determinant \(2B^2/\rho>0\).
With this side orientation, both residuals are nonnegative at
the old pair \((q_0,p_0)\) for every \(v\in K\), by feasibility
of \(P_c\). Let \(a^{(1)}=a_0\) and
\(a^{(2)}=d_0\). The old and new \(i\)-th residuals vanish at
the same anchor \(a^{(i)}\), and their difference is affine in
\(v\) with linear coefficient \(O(\varepsilon_q)\). Hence
\begin{equation}\label{eq:anchor-difference}
 |f_i(q_1,p_1;v)-f_i(q_0,p_0;v)|
 \le C\varepsilon_q |v-a^{(i)}|.
\end{equation}
At the limit the two normalized outward forms are
\((-1,1-1/B)\) and \((1/B-1,1)\). They strictly expose
\(a_0\) and \(d_0\) on \(H\), respectively. The old side
normals remain in fixed compact subsets of the interiors of
those normal cones. Thus on \(H\) the old residuals bound the
distance to their respective anchors from below by a constant
multiple. Indeed each residual vanishes at its anchor and has
a positive deficit at each of the other vertices of \(H\).
Convex combination then gives the distance bound. Since \(K\)
is within Hausdorff distance \(O(h)\) of \(H\), the old residuals
also satisfy
\[
 f_i(q_0,p_0;v)\ge c|v-a^{(i)}|-C_0h
 \qquad(v\in K).
\]
Choose a fixed \(L>2C_0/c\). For \(|v-a^{(i)}|\ge Lh\),
\eqref{eq:anchor-difference} and \(\varepsilon_q=o(1)\) give
\(f_i(q_1,p_1;v)\ge 0\) for small \(h\). For
\(|v-a^{(i)}|\le Lh\), exact feasibility of the old pair and
\eqref{eq:anchor-difference} give
\(f_i(q_1,p_1;v)\ge -CLh\varepsilon_q\).
The exact old feasibility at these near points is the step that
saves an order of \(h\) in the repair.

Both residuals are affine in \(p\). In direction
\(\bar n=(-1,1)\) their derivatives are, respectively,
\[
 -q_x-q_y+v_x+v_y,\qquad -q_x-q_y-v_x-v_y .
\]
At \(q=q_1\) both are at least \(2B-2-O(h)>0\) uniformly on
\(K\), since \(|v_x+v_y|\le 2+O(h)\). A single shift
\(\widetilde p_1=p_1+C_1 h\varepsilon_q\bar n\), for a sufficiently
large constant \(C_1\), repairs both inequalities for all of \(K\).
Their opposite inequalities follow by central symmetry.
The shift tends to zero. By the nonzero limiting determinant,
the new hull
\(\widetilde P_1=\operatorname{conv}\{\pm q_1,\pm\widetilde p_1\}\)
has four actual vertices and retains the side order for small \(h\).
The estimates cover either sign of \(B-b\).

\paragraph{Comparing the actual gauge costs.}
All maximizing polar forms along the segment from \(p_0\) to
\(p_1\) are \(\bar n+O(h)\). To see this, the segment is in a
fixed compact set in the interior of the normal cone of
\(H^\circ\) at \(\bar n\), bounded away from the origin. For any
point \(p\) of that compact set and \(m_H\in H^\circ\), the
vertex gaps in \(H^\circ\) give
\[
 (\bar n-m_H)\cdot p\ge c_1|\bar n-m_H|.
\]
The common inner-ball bound and the \(O(h)\) Hausdorff distance
of \(K\) from \(H\) give \(O(h)\) Hausdorff distance between their
polars. For a maximizer \(m\in K^\circ\) at \(p\), compare \(m\)
to \(m_H\in H^\circ\) within \(Ch\), and use maximality against a
point of \(K^\circ\) within \(Ch\) of \(\bar n\). The left side
is \(O(h)\), so \(m=\bar n+O(h)\). The support inequalities from
maximizers at the two endpoints now give
\[
 N_K(p_1)-N_K(p_0)
 =\bar n\cdot(p_1-p_0)+O(h\varepsilon_q).
\]
The repair changes the gauge by \(O(h\varepsilon_q)\), by the
uniform gauge Lipschitz bound. Positive homogeneity gives the
exact change in twice the radial gauge as \(2(B-b)N_K(\bar v)\).
Using \(N_K(\bar v)=1-O(h^2)\), set
\[
 F_0(b,v)=2b+2\bar n\cdot p(-bv).
\]
The comparison becomes
\[
 c_K(\widetilde P_1)-c_K(P_c)
 \le F_0(B,\bar v)-F_0(b,\bar v)+O(h|Z-T|).
\]
The mixed \(b,v\) derivatives of \(F_0\) are bounded near
\((B,c_0)\). Taking the \(b\)-difference first gives
\begin{align*}
 &F_0(B,\bar v)-F_0(b,\bar v)
   -F_0(B,c_0)+F_0(b,c_0)\\
 &\hspace{12mm}=O(|B-b|\,|\bar v-c_0|)=O(h|Z-T|).
\end{align*}
At \(v=c_0\), the intersection is
\((-b/(2b-1),b/(2b-1))\), so \(F_0(b,c_0)=G(2b)\), where
\[
 G(Z)=Z+\frac{2Z}{Z-1},\qquad
 G(Z)-G(T)=\frac{(Z-T)^2}{Z-1}.
\]
Since \(W\le c_K(\widetilde P_1)\) and \(c_K(P_c)-W=O(h^2)\),
it follows that \(|Z-T|^2\le C(h^2+h|Z-T|)\).
Dividing by \(h^2\) bounds \(|Z-T|/h\) and proves
\begin{equation}\label{eq:radial-rate}
 Z=T+O(h).
\end{equation}

\section{Finite scalar bounds and quantitative saturation}\label{sec:scalar}

The rates below follow from the finite rows of
\cite[Lemma~3.1 and proof of Lemma~6.1]{Decagon}. The radial
reset allows us to use the scalar envelope of
\cite[Proposition~6.2]{Decagon} with an \(O(h)\) error.
For clarity, the error control and saturation are given here.

Since \(Q,S\ge1\), we have \(Z/2\le M\le Z-1\). Let \(m\)
be the projection of \(M\) to \([B,\rho]\).
By \eqref{eq:radial-rate}, \(m=M+O(h)\). Write
\[
 t=\frac{m}{T},\qquad
 \lambda=\frac{2m-T}{\tau},\qquad
 v_*=\lambda u,\qquad U=\lambda\sigma .
\]
Thus \(t_h=t+O(h)\), \(0\le\lambda\le1\), and \(v_*\ge0\).
The loss inequality \eqref{eq:local-loss} and
\((Q-S)^2=(2M-Z)^2\) give
\[
 R\le
 \frac{(2M-Z)^2Zu[\sigma(Z-1)-Zu]}{2(Z-1)^3}
 +O(h).
\]
The error is \(O(h)\) since \(h=\delta\) and the inherited loss
error is \(O(h^3)\) before dividing by \(h^2\).
The coefficients are bounded and the denominator stays positive.
Replacing \(Z,M\) by \(T,m\) therefore costs \(O(h)\). Using
\(\tau T=1\), \(\rho^2=2\) and \(\rho\tau=s_0\) gives
\begin{equation}\label{eq:finite-loss}
 R\le \frac{v_*(s_0 U-v_*)}{4\rho}+O(h).
\end{equation}

\paragraph{The two caps.}
The short, outer and inner rows
\eqref{eq:short-row}--\eqref{eq:inner-row}, together with
\(F\ge0\), give \(\sigma\le 1/t_h+1/(M-1)+O(h)\).
Both \(t_h\) and \(1-t_h\) are bounded below. Replacing the two
denominators using \(m,t\) and multiplying by \(\lambda\), we use
the two factorizations in \cite[(4.3)]{Decagon},
\[
 \frac1{s_0}-\frac{\lambda}{t}
   =\frac{(\rho-m)T^3}{\rho m},\qquad
 T-\frac{\lambda}{m-1}
   =\frac{(\rho-m)T}{m-1}.
\]
Both are nonnegative. The first cap is \(U\le\sigma_*+O(h)\).

For the second cap, the vertex count leaves one actual vertex
\(c\to c_0\), with the other vertex limits separated from
\(c_0\). Radial locking in \cite[Lemma~5.1]{Decagon}
gives \(c-\bar v=O(h^2)\). The point \(j=A_h^{-1}c_0\in K\)
is \(c_0+O(h)\). In a convex representation \(j=\sum_v\theta_v v\), the
functional \(x+y\) gives total weight \(O(h)\) outside \(c\),
since \(c_0\) uniquely maximizes this functional on \(H\).
All other vertices have \(x\)-coordinate at most \(c_x+O(h)\).
Thus for a uniform constant \(C\),
\[
 j_x-c_x=\sum_{v\ne c}\theta_v(v_x-c_x)
 \le Ch\sum_{v\ne c}\theta_v=O(h^2).
\]
In particular \(j_x\le\bar v_x+O(h^2)\), which gives
\(a_1\le\alpha+\beta+O(h)\). The outer \(y\)-strip at \(\bar v\)
gives \(a_2\ge\gamma+\omega-1-O(h)\). Subtraction yields
the finite corner row of \cite[proof of Lemma~6.1, (6.2)]{Decagon},
\[
 u\ge -D_X+J-1-O(h).
\]
Set \(Y=-D_X-F\) and \(L_0=J+F\). The corner row and the outer row
then give
\[
 u\ge Y+L_0-1-O(h),\qquad
 \sigma\le Y+\frac1{t_h}-\frac{1-t_h}{t_h}L_0+O(h).
\]
Eliminating \(Y\) yields
\(\sigma\le u+1+1/t_h-L_0/t_h+O(h)\).
As \(L_0\ge-O(h)\), the second cap is
\[
 U\le v_*+\beta_*(m)+O(h),\qquad
 \beta_*(m)=\lambda(1+T/m).
\]
In particular \(\beta_*(\rho)=1+T/\rho\) and
\begin{equation}\label{eq:beta-deficit}
 \beta_*(\rho)-\beta_*(m)
 =\frac{(\rho-m)(2m+T^2/\rho)}{\tau m}.
\end{equation}
The factor multiplying \(\rho-m\) is bounded above and below by
positive constants on \([B,\rho]\). Both caps use only
multiplication by the nonnegative \(\lambda\), including when
\(\lambda=0\) or \(\sigma<0\).

\paragraph{Saturation and the remaining rows.}
Combining the caps with \eqref{eq:finite-loss} gives
\begin{equation}\label{eq:finite-envelope}
 R\le \Psi(v_*)+O(h),\qquad
 \Psi(v)=\frac{v[\min\{T,s_0v+3-\rho\}-v]}{4\rho}.
\end{equation}
The two branches meet at \(\rho\), where \(\Psi(\rho)=1/4\).
Their exact deficits are
\[
 \begin{aligned}
 \frac14-\Psi(\rho-d)&=\frac{\tau(d+d^2)}{4\rho}
   &&(0\le d\le \rho),\\
 \frac14-\Psi(\rho+d)&=\frac{\tau d+d^2}{4\rho}
   &&(d\ge0).
 \end{aligned}
\]
In particular the deficit bounds \(|v-\rho|\) from below by
\(\tau|v-\rho|/(4\rho)\). Put \(\epsilon=D+h\). Since
\(R\ge1/4-D\), \eqref{eq:finite-envelope} gives
\(v_*=\rho+O(\epsilon)\). We may now divide
\eqref{eq:finite-loss} by \(v_*\), which is bounded away from
zero, to obtain \(s_0 U\ge T-O(\epsilon)\).
The first cap gives \(U=\sigma_*+O(\epsilon)\).
It follows that \(U-v_*\ge \beta_*(\rho)-O(\epsilon)\).
The second cap and \eqref{eq:beta-deficit} give
\(m=\rho+O(\epsilon)\). In particular
\(\lambda=1+O(\epsilon)\), so
\(u=\rho+O(\epsilon)\) and \(\sigma=\sigma_*+O(\epsilon)\).

Finally put \(L_X=D_X+1/(M-1)\). The short and inner rows bound
\(L_X,L_0\) below by \(-Ch\). The outer row becomes
\[
 t_h(L_X+F)+(1-t_h)L_0
 \le 1-t_h\left(\sigma-\frac1{M-1}\right)+O(h)
 =O(\epsilon),
\]
because \(t_h=s_0+O(\epsilon)\) and
\(\sigma_*-1/(\rho-1)=1/s_0\). The positive lower bounds on the
weights and \(F\ge0\) give \(L_X,F,L_0=O(\epsilon)\) separately.
Thus the rates needed below are
\begin{equation}\label{eq:saturation}
 t_h=s_0+O(\epsilon),\qquad \sigma=\sigma_*+O(\epsilon),\qquad
 D_X=-T+O(\epsilon),\qquad F,J=O(\epsilon).
\end{equation}
In particular the outer-row expression satisfies
\begin{equation}\label{eq:outer-saturation}
 F+\sigma t_h+t_hD_X+(1-t_h)J=1+O(\epsilon).
\end{equation}

\section{Locating the extra vertex}\label{sec:insertion}

\subsection{Two slacks and the actual vertex}

The contact point \(k\) belongs to \(K\), and its polar slack is of order
\(h^2\). We use the outer sandwich strip to control the one adjacent
corner that this polar slack alone cannot exclude. For \(v\in K\) set
\[
 r(v)=1-n\cdot v,\qquad o(v)=1+h-\bar n\cdot A_hv .
\]
Both functions are affine and nonnegative on \(K\). The contact
information \eqref{eq:contact-point} gives \(r(k)=O(h^2)\) and
\[
 \bar n\cdot k=1+h(F+\sigma t_h)+O(h^2).
\]
Since \(\bar n X_h=(-D_X,J)\) and \(k=(-t_h,1-t_h)+O(h)\), the
saturation estimates \eqref{eq:outer-saturation} give
\begin{equation}\label{eq:contact-outer-slack}
 \frac{o(k)}{h}
 =1-\{F+\sigma t_h+t_hD_X+(1-t_h)J\}+O(h)
 =O(D+h).
\end{equation}

At a vertex \(v=(v_x,v_y)\) tending to \(a_0\), the outer strip
\(\bar n\cdot A_hv\le 1+h\) implies
\[
 \frac{r(v)}{h}\ge -1-(E+D_X)v_x+(F+J)v_y .
\]
The expression on the right tends to
\(\sigma_*-T-1=1/s_0-1>0\). Thus each of the two split vertices
has \(r(v)\ge ch\) for some \(c>0\). At every vertex whose limit lies
off the closed edge \([a_0,d_0]\), the limiting form
\(\bar n=(-1,1)\) has strict slack, so \(r(v)\ge c\) there.

The remaining corner vertex is exactly \(d_0\). The side of \(P_c\)
through \(d_0\) and \(-q_c\) has a linear form \(\ell_h\) with
\(\ell_h\le1\) on \(K\) and \(\ell_h(d_0)=1\). As
\(-q_c\to(B,B)\), the form tends to \((1/B-1,1)\), which strictly
exposes \(d_0\) in \(H\). Every other vertex of \(K\) has a limit
different from \(d_0\) and hence strict slack for \(\ell_h\) at small
\(h\). In any convex representation of \(d_0\), the equality
\(\ell_h(d_0)=1\) forces each positive weight onto a vertex with
\(\ell_h=1\). Only the vertex tending to \(d_0\) can receive weight,
so it equals \(d_0\). Its outer slack is
\[
 o(d_0)=h(1-J)\ge ch,
\]
since \(J=O(D+h)\).

Write \(k=\sum_v\theta_v v\) with \(\theta_v\ge0\),
\(\sum_v\theta_v=1\), summing over actual vertices of \(K\). Affineness
and nonnegativity of the slacks give
\[
 \sum_{\text{split }v}\theta_v=O(h),\qquad
 \sum_{\text{off-edge }v}\theta_v=O(h^2),\qquad
 \theta_{d_0}=O(D+h).
\]
The first two bounds use \(r(k)=O(h^2)\), and the third uses
\eqref{eq:contact-outer-slack}. Thus the extra vertex \(z=(x,y)\) has
\(\theta_z=1-O(D+h)\). The bodies have bounded diameter, so
\(\lvert z-k\rvert=O(D+h)\). In particular, \(s=-x\) satisfies
\[
 s=t_h+O(D+h)=s_0+O(D+h).
\]
The scale-saving step for the lift is to use the polar slack at \(z\)
itself. Affineness and the weight of \(z\) give
\(r(z)\le r(k)/\theta_z=O(h^2)\). Substitution into \(r(z)=1-n\cdot z\)
yields
\begin{equation}\label{eq:vertex-normal-lift}
 \frac{y-x-1}{h}
   = E s+Fy+O(h)
   = F+\sigma s+O(h)
   = T+O(D+h).
\end{equation}
Indeed, the first equality and boundedness give \(y=1-s+O(h)\).
The final equality uses \(F=O(D+h)\),
\(\sigma=\sigma_*+O(D+h)\), and \(\sigma_*s_0=T\).
The slack contributes only \(O(h)\) after division by \(h\), even when
\(\lvert z-k\rvert\) is of the larger order \(D+h\).

\subsection{Order and uniformity}

The positive split direction fixes the vertex order in the chart
used for \eqref{eq:stability}. The split theorem gives, after extraction,
\[
 w-a_0=h g(1,2+\rho)+o(h),\qquad 1\le g\le\rho
 \qquad\text{\cite[Theorem~1.1 and \S3.2]{Split}.}
\]
In particular \(w_x<0\) and \(w_y>0\) for small \(h\).
The polar angle of \(w\) tends to the angle \(\pi\) of \(a_0\) from
below. The vertex \(z\) tends to \(z_0=(-s_0,1-s_0)\), whose angle
lies strictly between \(\pi/2\) and \(\pi\), and \(d_0\) has angle
\(\pi/2\). All other vertex limits are off the closed angular sector
between \(a_0\) and \(d_0\). A ray from the interior origin meets
the boundary of \(K\) in a unique point, so boundary order agrees
with angular order. The four vertices \(a_0,w,z,d_0\) are therefore
consecutive in clockwise order in this chart.

To obtain a common neighborhood and constants, suppose no choice of
\(C,r_0,D_0\) satisfies the upper conclusion of
Theorem~\ref{thm:stability}. For each positive integer \(j\) take
\(C=j\), \(r_0=D_0=1/j\). Choose \(K_j\) at these thresholds for which
at least one requirement fails: genuineness of the decagon, or
existence of an admissible marked chart with \(C_{\rm ch}\le j\)
satisfying the required order, displacement bound and
\eqref{eq:stability} with \(C=j\). Along this sequence
\(h=\delta\to0\) and \(D\to0\). Extract the source charts and
vertex limits as in Section~\ref{sec:setup}. The strict limiting
alternatives in that section leave the five opposite pairs of the
marked cell. The split theorem and the preceding argument give the
exact anchors, the order, and the insertion \(z\to z_0\). In this
extraction all constants in Sections~\ref{sec:reset}--\ref{sec:insertion}
are finite, and \(\lVert A_h-I\rVert\) and \(\lvert w-a_0\rvert\)
are \(O(h)\). The extracted charts give the asserted bound for all
large \(j\), contradicting the choice of the bodies. This yields one
admissible marked chart for each body in the common neighborhood.

The envelope bound in Section~\ref{sec:scalar} also gives
\(R\le 1/4+O(h)\) along every such extraction. If no common \(C\) and
\(r_0\) gave \(R\le 1/4+C\delta\) throughout the vertex-count class
with \(0<\delta\le r_0\), we could choose
\(0<\delta_j\le1/j\) with \(R_j>1/4+j\delta_j\). This sequence has
\(D_j=0\), so its extracted charts satisfy \(R_j\le1/4+C'\delta_j\)
for a finite \(C'\), a contradiction. Multiplying by \(\delta^2\)
gives Corollary~\ref{cor:remainder}.

\section{Sharp tangential dependence on the deficit}\label{sec:sharpness}

Use the witness family of \cite[\S7]{Decagon}. For fixed sufficiently
small \(\eta>0\), write \(s_\eta=s_0+\eta\),
\(m_\eta=T+1/s_\eta-\eta\). The original witness has opposite
vertex pairs generated by
\[
 e_1,\quad (1-e,1-Te),\quad d_0,\quad
 z_e=(-s_\eta,1-s_\eta+s_\eta m_\eta e),\quad
 w_e=(-1+\rho e,2Te).
\]
In particular \(a_0=-e_1\) is one of its split vertices. For all
sufficiently small \(e>0\) at fixed \(\eta\), it is a genuine decagon
and \(0<\delta\le e+(2+\rho)e^2\) by
\cite[Lemmas~7.1--7.2]{Decagon}.
The actual centered minimum and a feasible unrestricted comparison
give \(W-V\ge c_\eta e^2-O_\eta(e^3)\) by
\cite[Proposition~7.7]{Decagon}, where
\begin{align*}
 c_\eta
 &=\frac{(\tau-2\eta)^2 T(m_\eta-T)}{2\rho}\\
 &=\frac14-\frac{7(2+\rho)}8\,\eta+O(\eta^2).
\end{align*}
The expansion follows by differentiating the displayed expression
with \(m_\eta-T=1/(s_0+\eta)-\eta\).

Let \(\eta_j\downarrow0\). After fixing each \(\eta_j\), choose \(e_j>0\)
small enough that \(e_j=o(\eta_j)\), the genuine-vertex and sandwich
conclusions hold, and, writing \(K_j\) for the resulting witness,
\((W(K_j)-V(K_j))/e_j^2\ge c_{\eta_j}-\eta_j^2\).
This choice uses only the fixed-\(\eta\) comparison. For any prescribed
\(r(\delta)\to0\), we may further choose \(e_j\) so that
\(\lvert r(\delta_j)\rvert\le\eta_j^2\), using
\(0<\delta_j\le e_j+(2+\rho)e_j^2\).
The sandwich gives
\[
 R_j\ge\frac{c_{\eta_j}-\eta_j^2}{(1+(2+\rho)e_j)^2},
\]
so \(D_j=O(\eta_j)\) and the decagon upper limit gives \(R_j\to1/4\).
The same bounds give
\[
 \frac{c_{\eta_j}-\eta_j^2}{R_j}
 \le \left(\frac{\delta_j}{e_j}\right)^2
 \le (1+(2+\rho)e_j)^2.
\]
In particular \(\delta_j/e_j\to1\).

\subsection{Comparing marked charts}

Consider an arbitrary admissible marked chart sequence for these
witnesses, with a fixed control bound, and let \(L_j\) be its
linear coordinate maps. The original witnesses are \(O(e_j)\) from
\(H\) in Hausdorff distance by the witness sandwich. In the new
charts, the sandwich and near-identity control put their images
\(O(\delta_j)=O(e_j)\) from \(H\). The uniform inner and outer ball
bounds for these two families bound \(L_j\) and \(L_j^{-1}\). Every
subsequential limit of \(L_j\) is therefore a linear symmetry of \(H\).

The two split vertices tend to \(a_0\) in the original coordinates.
In the new chart their pair must tend to one of the two split
corners \(\pm a_0\), by the marked vertex counts and the fact that
the limiting map preserves the vertices of \(H\). The other two
opposite corner pairs are simple. After a central sign, the
limiting symmetry fixes \(a_0\). The witness insertion limit \(z_0\)
lies on an open edge adjacent to \(a_0\), so its image must be the
noncorner limit adjacent to \(a_0\) in the marked chart. The fixed
neighborhood of \(z_0\) in that chart meets the boundary of \(H\) only
on the open edge from \(a_0\) to \(d_0\). Thus the symmetry preserves
\([a_0,d_0]\) and fixes \(d_0\). The two fixed corners are linearly
independent, so the sign-adjusted limiting symmetry is the identity.
A central sign leaves the normalized body itself unchanged.

For any extraction with this alignment the preimage of exact
\(d_0\) must eventually be the witness vertex \(d_0\), the only
vertex tending there. The preimage of exact \(a_0\) is either
\(a_0\) or \(w_{e_j}\). In the first case \(L_j=I\) after the
sign adjustment. In the second case the two exact anchor images give
\begin{equation}\label{eq:witness-shear}
 L_j=S_{e_j}:=
 \begin{pmatrix}
 (1-\rho e_j)^{-1} & 0\\[2pt]
 2Te_j(1-\rho e_j)^{-1} & 1
 \end{pmatrix}.
\end{equation}
The preimage of the marked insertion is \(z_{e_j}\). Its tangential
parameter is thus \(s_{\eta_j}\) in the first case and
\(s_{\eta_j}/(1-\rho e_j)\) in the second case. Since any subsequence
allows the preceding extraction, in each fixed-control chart
sequence the tangential displacement satisfies
\begin{equation}\label{eq:witness-chart-drift}
 -x_j-s_0=\eta_j+O(e_j).
\end{equation}

In the particular chart supplied by Theorem~\ref{thm:stability}, the
upper estimate and \eqref{eq:witness-chart-drift} give
\(D_j\ge c\eta_j\), since \(\delta_j=o(\eta_j)\).
Together with \(D_j=O(\eta_j)\), this makes the tangential displacement
of order \(D_j\) in every admissible marked chart sequence with a
fixed control bound. If \(f(D)=o(D)\), the prescribed remainder
\(r(\delta_j)\) and \(f(D_j)\) are both \(o(\eta_j)\). Equation
\eqref{eq:witness-chart-drift} excludes a uniform tangential bound
\(C\{f(D)+r(\delta)\}\), even when a chart may be chosen for each
body. This proves the asserted sharp linear order in the shortfall.

\subsection{Chart dependence of the normal lift}

In the second alignment of \eqref{eq:witness-shear}, the image of the
original vertex \(a_0\) is the new split vertex \(w'\), with
\[
 w'-a_0=-\frac{\rho e_j}{1-\rho e_j}(1,2+\rho).
\]
Its angle is just above \(\pi\), while the insertion and \(d_0\)
follow \(a_0\) clockwise. The clockwise order is \(w',a_0,z,d_0\).
The ordered chart constructed in Section~\ref{sec:insertion} therefore
uses the first alignment. Indeed, any infinite subsequence of its maps
different from \(\pm I\) has a further sign-adjusted extraction in the
second alignment, which reverses the split order. Consequently the
original witness coordinates are admissible for all large \(j\).

Let \(\widehat A_j\) be the map from that ordered chart, expressed
in the original witness coordinates, for the sandwich at scale
\(h=\delta_j\). Then \(\widehat A_j S_{e_j}^{-1}\) gives the same sandwich
for \(S_{e_j}K_j\). It is \(I+O(\delta_j)\) because
\(\widehat A_j=I+O(\delta_j)\), \(S_{e_j}^{-1}=I+O(e_j)\) and
\(e_j=O(\delta_j)\). The transformed body has the required markings.
Thus the second alignment is itself an admissible marked chart. For
\((x_j',y_j')=S_{e_j}z_{e_j}\) its normalized lift satisfies
\[
 \frac{y_j'-x_j'-1}{\delta_j}
 =\frac{e_j}{\delta_j}s_{\eta_j}
     \left(m_{\eta_j}+\frac{\rho-2T}{1-\rho e_j}\right)
 \longrightarrow T+s_0(\rho-2T)=\tau.
\]
The joint estimate \eqref{eq:stability} concerns the positively
ordered chart constructed in Section~\ref{sec:insertion}. The
tangential sharpness statement applies in both alignments.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Scope and further directions.}
Theorem~\ref{thm:stability} gives one positively ordered chart for
the upper estimate. Its sharp tangential statement concerns every
admissible marked chart sequence for the chosen witnesses.
Section~\ref{sec:sharpness} exhibits a reversed chart with a different
limiting lift. The constants and neighborhood are non-effective.
The optimal error depending on \(\delta\) alone remains open.
Corollary~\ref{cor:remainder} gives a cubic upper remainder.
The sign of the finite correction and the exact inequality with
coefficient \(1/4\) in a whole neighborhood remain open here.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release
Standard (AIM-R), his own published research and verification protocol,
version~2.6, editorial edition~2~\cite{Standard}, with its organization
and readability companion~\cite{Readability}. The theorem and corollary
are provisional candidates conditional on the specific inputs in
Section~\ref{sec:setup}. The Research Assurance Record and claim coverage
map identify the analytic proof, predecessor passages, AI reviews, and
finite checks at their respective scopes.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted with exploration, proof development, checking and
manuscript preparation. ChatGPT (OpenAI), reported as GPT-6 Astra Pro,
provided a briefed component review of the precursor proof with visible
project memory and three shared-context AI subtasks. Claude (Anthropic),
reported as Claude Opus~5.5, provided two substantive adversarial reviews
of the complete private Revision~1 article, with project memory visible in
both. A separate ChatGPT audit reconstructed representative arguments from
the Version~1 article before its final editorial changes, in a temporary
chat with no visible inherited project history. It found no required
exposition repair. The verification report records the scope and conditions
of these reviews and identifies the editorial changes. Robert Barritz directed the work
and retains responsibility for release and corrections. No qualified
human mathematical examination or formal proof verification is documented.

\paragraph{Tools and supporting material.}
The support carries the article, \LaTeX\ sources, exact cited material,
review evidence and the Verification and Reproducibility Report at
\begin{quote}\footnotesize
\nolinkurl{report/PLANAR_DECAGON_EDGE_VERTEX_STABILITY_VERIFICATION_REPORT_V1_20261107.pdf}.
\end{quote}
The verifier checks file identities and can replay the two GPT suites
and the Claude finite checks. The written proof supplies the continuous
estimates and quantifiers. The report gives commands and verification
limits.

\paragraph{Reuse and corrections.}
Original material is intended for CC0~1.0 Universal reuse upon publication.
Included material retains its applicable notices and terms.
Corrections can be reported at \url{https://tally.so/r/XxVr7O},
identifying this edition and the affected statement.

\Needspace{14\baselineskip}

\end{document}